\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={From Bell Pairs to the Halting Problem},
  pdfauthor={Sayed Barez},
  pdfsubject={Decidability of quantum entropy inequalities on graphs}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\nat}{\mathbb N}
\newcommand{\QC}{\mathcal Q}
\newcommand{\BC}{\mathcal B}
\newcommand{\LC}{\mathcal L}
\newcommand{\hh}{\widehat H}
\newcommand{\hc}{h^\circ}
\DeclareMathOperator{\TC}{TC}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Span}{span}
\allowdisplaybreaks[2]
\title{From Bell Pairs to the Halting Problem}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We determine the degree threshold for deciding linear inequalities in joint quantum entropies of pairs. On graphs of maximum degree three, single maximally mixed qubits and Bell pairs generate the exact cone of observations. On a fixed bipartite graph of maximum degree four, three integer linear forms yield a continuous function $\beta$ with $\beta(4n+1)=-1$ if program $n$ halts and $\beta(4n+1)=1$ otherwise. In each fixed output dimension, every cone generated by a computably enumerable set of rational vectors is an exact integer linear image of pair entropy vectors on a fixed graph. We derive undecidability for tensor-norm inequalities of fixed order. Under a one-bit entropy budget, one fixed score has supremum Chaitin's $\Omega$, and the local dimension needed for accuracy $2^{-k}$ eventually exceeds every total computable function of $k$.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $G=(V,E)$ be a finite simple graph. Associate a finite-dimensional quantum system to each vertex, and let $\rho$ be a mixed state on their tensor product. The observations are
\[
  p_G(\rho)=\bigl(S(\rho_{ij})\bigr)_{ij\in E},
  \qquad S(\sigma)=-\tr(\sigma\log_2\sigma).
\]
We write $p_{ij}=S(ij)$ and allow arbitrary finite local dimensions. The graph records which joint entropies we measure. Correlations between any systems are allowed, including systems at nonadjacent vertices.

For an integer row $c$ on $E$, we ask whether $c\cdot p_G(\rho)\ge0$ for every state. This also covers rational rows by clearing denominators.

\begin{theorem}[Degree threshold]\label{th:threshold}
Let $K\subseteq\nat=\{0,1,\ldots\}$ be the halting set for a fixed universal programming language.
\begin{enumerate}
\item For maximum degree at most three, the $|V|+|E|$ tests placing a maximally mixed qubit at one vertex or a Bell pair on one edge, with all remaining systems pure and independent, suffice.
\item On a fixed finite bipartite graph of maximum degree four there exist integer linear forms $A,B,C$ evaluated on $p_G(\rho)$ such that
\begin{equation}\label{eq:curve}
 \beta(x):=\min_{\rho:\,A>0}
  \frac{(2x^2-1)A-4xB+2C}{A}
   =2\dist\bigl(x,\,2\nat\cup(4K+1)\bigr)^2-1
 \qquad(x\in\R).
\end{equation}
Every minimum is attained by a finite-dimensional diagonal state. In particular,
\begin{equation}\label{eq:halting}
 \beta(4n+1)=
 \begin{cases}
 -1,&n\in K,\\
 +1,&n\notin K.
 \end{cases}
\end{equation}
Universal validity of integer linear inequalities on this graph is co-c.e.-complete under computable many-one reductions.
\end{enumerate}
\end{theorem}

At the test points in \eqref{eq:halting}, the value of the minimum has a gap of two. The curve is continuous on $\R$ and $4$-Lipschitz on $[0,\infty)$. The nonnegative even integers ensure that every $x\ge0$ has distance at most one to the label set. Inserting the label $4n+1$ changes the value there from $+1$ to $-1$. Figure~\ref{fig:curve} illustrates the formula with a finite set of labels.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{0.96pt}
\begin{picture}(411,80)(0,-9)
\linethickness{0.25pt}
\put(20,8){\line(0,1){57}}
\put(20,34){\vector(1,0){385}}
\put(408,34){\makebox(0,0)[l]{\small $x$}}
\linethickness{0.8pt}
\put(13,8){\makebox(0,0)[r]{\scriptsize $-1$}}
\put(13,34){\makebox(0,0)[r]{\scriptsize $0$}}
\put(13,60){\makebox(0,0)[r]{\scriptsize $1$}}
\put(20,-2){\makebox(0,0){\scriptsize $0$}}
\put(41,-2){\makebox(0,0){\scriptsize $1$}}
\put(62,-2){\makebox(0,0){\scriptsize $2$}}
\put(83,-2){\makebox(0,0){\scriptsize $3$}}
\put(104,-2){\makebox(0,0){\scriptsize $4$}}
\put(125,-2){\makebox(0,0){\scriptsize $5$}}
\put(146,-2){\makebox(0,0){\scriptsize $6$}}
\put(167,-2){\makebox(0,0){\scriptsize $7$}}
\put(188,-2){\makebox(0,0){\scriptsize $8$}}
\put(209,-2){\makebox(0,0){\scriptsize $9$}}
\put(230,-2){\makebox(0,0){\scriptsize $10$}}
\put(251,-2){\makebox(0,0){\scriptsize $11$}}
\put(272,-2){\makebox(0,0){\scriptsize $12$}}
\put(293,-2){\makebox(0,0){\scriptsize $13$}}
\put(314,-2){\makebox(0,0){\scriptsize $14$}}
\put(335,-2){\makebox(0,0){\scriptsize $15$}}
\put(356,-2){\makebox(0,0){\scriptsize $16$}}
\put(377,-2){\makebox(0,0){\scriptsize $17$}}
\put(398,-2){\makebox(0,0){\scriptsize $18$}}
\qbezier(20,8)(25.25,8)(30.5,21)
\qbezier(30.5,21)(35.75,8)(41,8)
\qbezier(41,8)(46.25,8)(51.5,21)
\qbezier(51.5,21)(56.75,8)(62,8)
\qbezier(62,8)(72.5,8)(83,60)
\qbezier(83,60)(93.5,8)(104,8)
\qbezier(104,8)(114.5,8)(125,60)
\qbezier(125,60)(135.5,8)(146,8)
\qbezier(146,8)(156.5,8)(167,60)
\qbezier(167,60)(177.5,8)(188,8)
\qbezier(188,8)(193.25,8)(198.5,21)
\qbezier(198.5,21)(203.75,8)(209,8)
\qbezier(209,8)(214.25,8)(219.5,21)
\qbezier(219.5,21)(224.75,8)(230,8)
\qbezier(230,8)(240.5,8)(251,60)
\qbezier(251,60)(261.5,8)(272,8)
\qbezier(272,8)(277.25,8)(282.5,21)
\qbezier(282.5,21)(287.75,8)(293,8)
\qbezier(293,8)(298.25,8)(303.5,21)
\qbezier(303.5,21)(308.75,8)(314,8)
\qbezier(314,8)(324.5,8)(335,60)
\qbezier(335,60)(345.5,8)(356,8)
\qbezier(356,8)(366.5,8)(377,60)
\qbezier(377,60)(387.5,8)(398,8)
\put(41,8){\circle*{4}}
\put(125,60){\circle*{4}}
\put(209,8){\circle*{4}}
\put(293,8){\circle*{4}}
\put(377,60){\circle*{4}}
\end{picture}
\caption{The distance formula \eqref{eq:curve} with the illustrative set $\{0,2,3\}$ in place of $K$. Dots mark the five query points $4n+1$ for $0\le n\le4$.}
\label{fig:curve}
\end{figure}

\subsection{Background and method}

Chen's classical results encode computation by Shannon information and identify universal linear images of entropy and rank cones \cite{ChenImages,ChenDecision}. We use the finite test system, its decoder, and the binary linear models of \cite[Sections 2--3]{ChenImages}. The extension to quantum entropy requires control of every state, including entangled states. Even separable states can violate balanced classical entropy inequalities \cite{Sun,Fanizza}.

Our construction uses the repeated labels and paths of Peng \cite{Peng} and the spectral estimates and two-system tests of Berta, Fanizza and Fraser \cite{BFF}. The difficulty is to compare all marginal entropies of an adjacent pair of sites and their edge variables, throughout an arbitrarily long computation. Quantum marginals sharing a system need not have a common extension. We construct a single monotone submodular table on the whole path. Its local errors are bounded independently of the path length and the local Hilbert-space dimensions. Total correlation on every interval grows at most linearly with its length times the defect of the input. This permits the use of a single table for every branch of the computation.

Section~\ref{sec:small} proves the degree-three claim. Section~\ref{sec:images} states the two image theorems and deduces the curve. Sections~\ref{sec:path}--\ref{sec:estimates} prove the path extension lemma. Sections~\ref{sec:machine}--\ref{sec:flag} transfer the classical construction to quantum states and reduce the observations to pairs. Sections~\ref{sec:norm}--\ref{sec:logic} treat the tensor-norm, dimension and logical consequences.

\section{Pair entropies on graphs of maximum degree three}\label{sec:small}

For each $i\in V$ let $s_i\in\R^E$ be the incidence vector of $i$. For $ij\in E$ put $b_{ij}=s_i+s_j-2e_{ij}$, with $e_{ij}$ the coordinate unit vector. A maximally mixed qubit at $i$ gives $s_i$. A Bell pair at $i,j$ gives $b_{ij}$, since the pair itself is pure and each of its endpoints has one bit of entropy. In both examples the unused systems are in pure product states.

\begin{proposition}\label{prop:subcubic}
If every degree is at most three, the set of all $p_G(\rho)$ equals
\[
          \cone\bigl(\{s_i:i\in V\}\cup\{b_{ij}:ij\in E\}\bigr).
\]
Here $\cone$ denotes finite nonnegative linear combinations, including zero.
\end{proposition}
\begin{proof}
Given an entropy vector $p$ of a state, minimize $\sum_i h_i$ over $h_i\ge0$ subject to
\begin{align*}
 |h_i-h_j|&\le p_{ij}\le h_i+h_j &&(ij\in E),\\
 h_j+h_k&\le p_{ij}+p_{ik} &&(ij,ik\in E,\ j\ne k).
\end{align*}
The actual singleton entropies are feasible by the Araki--Lieb inequality, subadditivity and weak monotonicity. Every nonempty sublevel set is compact. At a minimizer write $m_{ij}=h_i+h_j-p_{ij}$. The constraints give
\[
       0\le m_{ij}\le 2h_i,\qquad m_{ij}+m_{ik}\le 2h_i.
\]
If $h_i>0$, then some incident edge has $m_{ij}=0$ or $m_{ij}=2h_i$. Otherwise $h_i$ could be decreased slightly. The constraints with $h_i$ on the right side of a weak monotonicity comparison only become weaker. If $m_{ij}=0$, at most two other incident edges remain, and if $m_{ij}=2h_i$, all other terms vanish. Thus $\sum_{j:ij\in E}m_{ij}\le2h_i$ at every vertex. Coordinatewise,
\begin{equation}\label{eq:decomposition}
 p=\sum_i\Bigl(h_i-\tfrac12\sum_{j:ij\in E}m_{ij}\Bigr)s_i
           +\tfrac12\sum_{ij\in E}m_{ij}b_{ij}.
\end{equation}
All coefficients are nonnegative.

Conversely, any prescribed coefficient of $s_i$ is the entropy of some finite-dimensional state at $i$. Any coefficient of $b_{ij}$ is the Schmidt entropy of some bipartite pure state. In both constructions one can interpolate between a point mass and a sufficiently large uniform distribution. Take independent tensor factors and group them at the vertices. Entropy additivity realizes the prescribed vector.
\end{proof}

This proves Theorem~\ref{th:threshold}(1). Under a budget $p_e\le1$, an integer linear score is unbounded if it is positive on any generator of zero budget. Otherwise its optimum is the maximum of zero and its scores on generators with budget one. Thus every finite optimum is an attained integer.

\subsection{A seven-vertex obstruction}\label{sec:example}
Take the bipartition $\{x,w,u\}$ and $\{a,b,c,z\}$. Join both $x$ and $w$ to all four vertices on the other side, and add the edge $uz$. Exactly two vertices have degree four. Consider
\[
       F(p)=\sum_{i\in\{a,b,c\}}(p_{xi}-p_{wi})-p_{xz}+3p_{zw}+4p_{zu}.
\]
The evaluations on all sixteen generators are given below.
\begin{center}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Vertex $i$ & $x$ & $a$ & $b$ & $c$ & $z$ & $w$ & $u$ & &\\
$F(s_i)$&2&0&0&0&6&0&4&&\\
\midrule
Edge $ij$ & $xa$ & $xb$ & $xc$ & $xz$ & $aw$ & $bw$ & $cw$ & $zw$ & $zu$\\
$F(b_{ij})$&0&0&0&10&2&2&2&0&2\\
\bottomrule
\end{tabular}
\end{center}
Give $x,a,b,c$ the same uniform classical bit, with $z,w,u$ constant. The first seven edges in the table have entropy one and the last two have entropy zero. Hence $F(p)=3-4=-1$. This example shows exactly where the elementary generator test can fail. The universal graph will be constructed separately.

\section{Universal images of entropy vectors}\label{sec:images}

For an $N$-partite state write $H(J)=S(\rho_J)$ in bits, $H(\varnothing)=0$. Its table is indexed by nonempty subsets of $[N]$. Define
\[
 \QC_N=\overline{\cone\{H(\rho)\}},\qquad
 \BC_N=\cone\{H(L_1X,\ldots,L_NX)\},
\]
where $X$ is uniform on a finite binary vector space, the $L_i$ are binary linear maps, and $H(L_1X,\ldots,L_NX)$ denotes the full entropy table of the indicated joint law. Every such law gives a diagonal density matrix. A row is \emph{balanced} if its coefficients on subsets containing any one party sum to zero. Equivalently, the row annihilates all modular tables $J\mapsto\sum_{i\in J}u_i$.

\begin{theorem}[Balanced images]\label{th:balanced}
For each $d\ge1$ there is a computable number $N=N(d)$ with the following property. For every computably enumerable set $D_*\subseteq\Q^d$ there is a balanced integer matrix $L$ with
\begin{equation}\label{eq:images}
                       L(\BC_N)=L(\QC_N)=\cone D_*.
\end{equation}
Each nonzero listed direction has a binary linear witness up to a positive scalar. The matrix can be computed from an enumerator for $D_*$ and $\dim\Span D_*$.
\end{theorem}

The image in \eqref{eq:images} can be nonclosed. The same identity holds for every cone between the two source cones. One can also purify each state and omit the additional system from all measurements.

\begin{theorem}[Pair observations at degree four]\label{th:graph}
For each $d\ge1$ there is a fixed finite simple bipartite graph $G_d$ of maximum degree four such that for every computably enumerable $D_*\subseteq\Q^d$ some integer matrix $L_G$ satisfies
\begin{equation}\label{eq:graph}
 \{L_G p_{G_d}(\rho):\rho\text{ a finite-dimensional state}\}
                  =\cone D_* .
\end{equation}
The same image is obtained on finite diagonal states, on the conic hull of binary linear laws, and on the projection of the closed quantum entropy cone onto the measured pairs. Each nonzero listed direction has a binary linear witness up to positive scale.
\end{theorem}

We use a common flag in Section~\ref{sec:flag} to realize entire conic combinations on individual finite states. The graph depends on the output dimension. The entries of the linear map encode the chosen enumeration.

\begin{proof}[Proof of Theorem~\ref{th:threshold}(2) from Theorem~\ref{th:graph}]
Let $\mathcal T=2\nat\cup\{4n+1:n\in K\}$ and apply Theorem~\ref{th:graph} to the computably enumerable set
\[
                         D_*=\{(1,t,t^2):t\in\mathcal T\}.
\]
The vectors for $t=0,2,4$ certify full span. Denote the rows of $L_G$ by $A,B,C$. For any input state there are finitely many nonnegative weights $\lambda_t$ such that
\[
                   (A,B,C)=\sum_{t\in\mathcal T}\lambda_t(1,t,t^2).
\]
When $A>0$ the quotient in \eqref{eq:curve} is the weighted average of $2(x-t)^2-1$ with weights $\lambda_t/A$. Each nearest label has a finite witness. This proves the minimum formula and \eqref{eq:halting}. Equation~\eqref{eq:graph} also realizes the minimizing ray at $A=1$.

When $A=0$, all three entries vanish. Therefore at $x=4n+1$ the numerator is nonnegative for every state exactly when $n\notin K$. This proves hardness. For the converse, enumerate all local dimensions and normalized states $ZZ^*/\tr(ZZ^*)$ with nonzero rational complex matrices $Z$. These are dense at each fixed format and the entropy is computable there. A strict violation is detected by successively refining approximations. Thus invalidity is computably enumerable.
\end{proof}

\paragraph{Why the span dimension is supplied.}
A bit shared on exactly $I\ne\varnothing$ gives the table $b_I(J)=\mathbf1_{I\cap J\ne\varnothing}$. These columns form a basis. In a vanishing linear combination the coefficient sum vanishes by evaluation at $[N]$, and evaluation at complements then gives all subset sums. Consequently $L(\QC_N)=0$ forces $L=0$. Computing a matrix for \eqref{eq:images} from an arbitrary enumerator alone would decide whether the enumerator ever prints a nonzero vector.

\section{A polymatroid on an alternating path}\label{sec:path}

We now prove Theorem~\ref{th:balanced}. The first step constructs a single polymatroid that controls the local data of an alternating path. Throughout the proof, conditional entropies and mutual informations with a table as subscript denote the usual linear combinations of its entries. For example,
\[
 I_h(X:Y\mid Z)=h(XZ)+h(YZ)-h(Z)-h(XYZ).
\]
A polymatroid is a normalized, monotone, submodular set function. In particular all its conditional entropies and conditional mutual informations are nonnegative.

Use a finite alphabet $V=U_0\sqcup U_1\sqcup E$ of two nonempty site types and edge labels. Give each label $R=100(2^{|V|}+|V|+1)$ physical registers, one distinguished. Put $r=R|V|$, let $\Omega$ be all registers and $\pi X$ the labels seen by $X$. These names impose no symmetry on a quantum input. Put
\[
 \kappa_a=H(a\mid\Omega\setminus a),\quad
 \kappa(X)=\sum_{a\in X}\kappa_a,\qquad \hh(X)=H(X)-\kappa(X).
\]
Here $H(a|B)=H(aB)-H(B)$ and juxtaposition denotes union. Strong subadditivity makes $\hh$ a polymatroid, i.e. normalized, monotone and submodular. Write $h(J)$ for $\hh$ at distinguished positions for $J$. Set
\[
 D=\sum_{a\ne b,\ \pi a=\pi b}\big(H(a|b)-\kappa_a\big),\qquad
 e=D+I_h(U_0:U_1).
\]
The forms $\hh(X),h(J),D,e$ are balanced with integer coefficients. Each cost is nonnegative. For any two register sets with the same labels, grow each to their union by adding alongside a sibling. The adjusted increments along either growth are nonnegative and sum to at most $D$. Thus
\begin{equation}\label{eq:sibling}
|\hh(X)-h(\pi X)|\le D .
\end{equation}
Identical repetitions of classical labels have $\kappa=D=0$. In general $\kappa_a$ may have either sign. The adjustment follows the idea of \cite{Peng}.

At each integer site $j$ put a fresh copy of $U_{j\bmod 2}$. On each consecutive pair of sites put a fresh copy of $E$. Two consecutive edges use the very same variables at the site they share. We call the two endpoints and the edge labels between them an adjacent packet.

\begin{lemma}[Path extension]\label{lem:path}
For any finite alternating path there is one polymatroid on its entire set of labels with the following properties.
\begin{enumerate}
\item Every adjacent two-site and edge table is within $C_0e$ of $h$ in sup norm.
\item On every interval of $j$ sites the total correlation of its site blocks is at most $C_0je$.
\end{enumerate}
The constant $C_0=10^{15}r^8$ works uniformly in path length and local dimensions.
\end{lemma}

Total correlation $\TC(Z_i:i)=\sum_i H(Z_i)-H(\bigcup_i Z_i)$ is nonnegative for disjoint blocks. Write $\TC(Z_i:i|B)=\sum_i H(Z_i|B)-H(\bigcup_i Z_i|B)$. Our construction first controls sums of errors along a longer path, then averages restrictions to translates of the requested path. The proof concludes in Section~\ref{sec:read}.

\subsection{Spectral concentration and partial traces}\label{sec:spectral}

Fix a state and a finite path before sending the number $n$ of independent copies to infinity. Write $[a]=2^{na}$ and $\lesssim$ for an inequality up to a factor $2^{o(n)}$, also in positive operator order. Let $\omega_X=\rho_X^{\otimes n}$. A positive operator $M$ belongs to $\LC_X(a)$ if for every $\epsilon>0$ its spectral projection on eigenvalues $\ge[-a-\epsilon]$ has $\omega_X$-probability tending to one.

Products on disjoint blocks add costs by the union bound, even on correlated inputs. On a trace-close input the good projection still has high mass, giving expectation at least $[-a-o(1)]$ by slowly decreasing the slack. An operator dominating $[-b]M$ up to a subexponential factor has cost at most $a+b$. Indeed if $P$ is its bad projection at slack $\epsilon$ and $Q$ the good projection of $M$ at slack $\epsilon/2$, then $\|PQ\|^2=\|PQP\|\lesssim[-\epsilon/2]$. Sandwiching $M$ by a projection $E$ of probability $1-o(1)$ also preserves its cost. For the bad projection of $EME$ the same argument bounds $\|PEQ\|^2$, and $EQ$ preserves a reference purification up to $o(1)$.

\paragraph{Typicality and a trace rule.}
Let $\Pi_X$ select eigenvalues of $\omega_X$ in $[-H(X)\pm n^{-1/4}]$ (the two endpoints use the bracket convention). Its mass tends to one by the law of large numbers with finite variance. Its rank is $\lesssim[H(X)]$ and $\Pi_X\lesssim[H(X)]\omega_X$. Any fixed sequence of high-probability projections preserves the reference vector up to $o(1)$ by telescoping.

\begin{lemma}[Partial trace]\label{lem:partial}
For $M\in\LC_{XY}(a)$,
\begin{equation}\label{eq:trace}
\tr_X M\in\LC_Y(a-H(X|Y)).
\end{equation}
\end{lemma}
\begin{proof}
Let $P$ be the spectral projection where the claimed bound fails at slack $\epsilon$, and $Q$ the good projection for $M$ at slack $\epsilon/2$. For a purification $\psi$, put $\phi=\Pi_Y\Pi_{XY}\psi$. Its reduced matrix is bounded by $[-H(X|Y)]I_X\otimes\omega_Y$ up to subexponential factors, by the two spectral cutoffs. Then
\[
\begin{aligned}
 |\langle\psi|QP|\phi\rangle|^2
 &\le [a+\epsilon/2]\tr(MP\phi_{XY}P)\\
 &\lesssim [a+\epsilon/2-H(X|Y)]\tr((\tr_XM)P\omega_YP)
 \le[-\epsilon/2].
\end{aligned}
\]
The matrix element differs from $\langle\psi|P|\psi\rangle$ by $o(1)$, proving \eqref{eq:trace}.

For completeness, the bound on $\phi_{XY}$ uses $\Pi_{XY}\omega_{XY}\Pi_{XY}\lesssim[-H(XY)]I$ first, then $\Pi_Y\lesssim[H(Y)]\omega_Y$. In particular it does not require the two projections to commute.
\end{proof}

\subsection{Matching two disjoint groups of registers}\label{sec:match}

For $\E_{\omega_X}M=\tr_X((\omega_X\otimes I)M)$, compress by $\Pi_X$ in \eqref{eq:trace} and use the lower spectral cutoff there. This gives cost $a+I(X:Y)$ on $Y$. Partial expectation is positive by cyclicity on the traced factor.

\paragraph{A second transfer rule.}
Suppose a vector $v$ differs by $o(1)$ from a purification of $\omega_{XY}$, and $M\in\LC_Y(a)$. Its unnormalized marginal on $X$ after the effect $M$ dominates $[-a-H(X)-o(1)]Q_X$ for a projection of $\omega_X$-mass $1-o(1)$. Indeed use a good projection of $M$ with slack tending slowly to zero. The marginal after this projection is trace-close to $\omega_X$. By the rank of $\Pi_X$, its largest $\rk\Pi_X$ eigenvalues carry mass $1-o(1)$, and those among them below $[-H(X)-2n^{-1/4}]$ carry $o(1)$. Take the spectral projection above that threshold.

\paragraph{Two-block projections and matches.}
For disjoint blocks $X,Y$, take $P_{XY}$ to be the spectral projection above $1/2$ of $Q\Pi_{XY}Q$ for $Q=\Pi_X\otimes\Pi_Y$. It has high probability by telescoping, rank $\lesssim[H(XY)]$ and
\[
 \tr_XP_{XY}\lesssim[H(X|Y)]\Pi_Y
\]
by $P_{XY}\le2Q\Pi_{XY}Q\lesssim[H(XY)]Q\omega_{XY}Q$. Interchange $X,Y$ freely.

Take four disjoint ports $U,W,L,J$ carrying identical label sets $Z$. A port can contain a whole bundle of registers. Write $i=I(U:L)$, $j=I(W:J)$, $\ell=I(UW:LJ)$ and $b=\min(i,j)$. Following Berta, Fanizza and Fraser \cite[Lemma 4]{BFF}, define
\[
 T_0=[b]\E_{\omega_{LJ}}(P_{UL}P_{WJ}),\qquad
 T=T_0/\max(1,\|T_0\|_\infty).
\]
The expectation is bounded by either single average, of norm $\lesssim[-i]$ or $\lesssim[-j]$ by typical support and the partial trace estimate. The divisor is subexponential. Weighted transfer gives $T\in\LC_{UW}(\ell-b)$. By \eqref{eq:sibling} the three informations are within $3D$ of $h(Z)$, giving $T^2\in\LC_{UW}(12D)$.

The four ports and the mutual informations in this definition use one reference state. The resulting operator acts only on $U,W$. In the actual construction those arguments may come from independent packets. Section~\ref{sec:joins} accounts for the probability cost of applying the test in that case.

\subsection{Trace bounds and flattening norms}\label{sec:cuts}

Tracing one or both ports in the match gives
\begin{equation}\label{eq:match}
\tr_U T^2\le\tr_U T\lesssim[\kappa(U)+2D]I,\qquad
 \tr T\lesssim[h(Z)+\kappa(UW)+7D].
\end{equation}
Indeed $\tr_U P_{UL}\lesssim[H(U|L)]I$, where $H(U|L)\le\kappa(U)+2D$. In the first estimate the other average contributes $[-j]$. For the second, use the analogous trace bound on $W$ and $b\le h(Z)+3D$.

\begin{lemma}[Norm bounds across cuts]\label{lem:cut}
On a pure vector with spectators, $T$ multiplies both the operator norm and the nuclear norm of any flattening respecting each port by at most $2^{o(n)}$.
\end{lemma}
\begin{proof}
When both ports lie on the same side of the cut, the bound follows from contractivity. For a cut separating the ports, proceed as follows. For a purification $q$ of $\omega_{LJ}$ and a basis $(k)$ of $L,J$ and its purifier, set
\[
 F_k=[i/2]\langle q|P_{UL}|k\rangle,\qquad
 G_k=[j/2]\langle k|P_{WJ}|q\rangle .
\]
Then $T$ is $\sum_k F_k\otimes G_k$ times a scalar at most one. The projection identity and the single average give $\sum F_k F_k^*\lesssim I$. Also
\[
 \sum G_k G_k^*=[j]\tr_J(P_{WJ}(I\otimes\omega_J)P_{WJ})
       \lesssim [j-H(J)]\tr_J P_{WJ}\lesssim I .
\]
Factor $\sum_k F_k Z'G_k^{\mathsf T}$ through the block row of the $F_k$, a block diagonal repeating $Z'$, and the column of the $G_k^{\mathsf T}$. This proves the operator norm assertion. Operator and trace norm duality under the Hilbert--Schmidt pairing gives the nuclear assertion since the induced linear operation is self-adjoint. Tensoring with identities on spectator systems preserves these bounds.
\end{proof}

\section{Joining the packets and controlling the errors}\label{sec:estimates}

\subsection{Registers and disjoint tests}\label{sec:packets}

Use $M$ independent purifications of the full $n$-copy input. Packet $i$ covers sites $i-1,i$ and a fresh edge. Write $\hc_j$ for the value $h(U_z)$ at site $j$ of parity $z$, $h_*=h(V)$ and $B_*=\sum_{j=1}^{M-1}\hc_j$. Each packet has two control bundles, one per site, each carrying all variables of its site. Join neighboring controls on their shared site by $P$. The two free ends remain untested. Other active registers form the data described next.

The roles of the registers in three consecutive packets can be summarized as follows. Each arrow stands for a family of tests on disjoint ports.
\[
\begin{array}{lccccc}
 & i-1 && i && i+1\\[2pt]
 \text{Controls} & C_{i-1} &\overset{P}{\longleftrightarrow}& C_i &\overset{P}{\longleftrightarrow}& C_{i+1}\\
 \text{Ordinary data} & O_{i-1} &\overset{T}{\longleftrightarrow}& O_i &\overset{T}{\longleftrightarrow}& O_{i+1}\\
 \text{Additional data} & E_{i-1} &\overset{T}{\longleftrightarrow}& E_i &\overset{T}{\longleftrightarrow}& E_{i+1}
\end{array}
\]
The controls compare whole sites. Ordinary data provide the subset entropies. The additional data control the loss in restoring monotonicity.

Use two colors $A,B$ and two ordinary replicas $s=0,1$ in each packet. Every match below uses $T$ with its own two endpoint ports. The reference ports $L,J$ only define the operator. They can be reused from the template.

\paragraph{Ordinary data, separately in each replica.}
\begin{itemize}
\item For every $\varnothing\ne Z\subseteq V$ take an $A$-group $G_{i,s,Z}$ with a single register for each label in $Z$. For each label make one hub of each color, a set of ports of that label. Match each occurrence in a group to its own port in its $B$-hub.
\item Match a fresh bridge port of the $A$-hub to one of the $B$-hub. Match a representative in the $B$-hub to a fresh singleton dummy in $A$.
\item For each shared label at a link, and every pair of replicas $(s,t)$, match a fresh $B$-hub port of replica $s$ on the left to an $A$-hub port of replica $t$ on the right.
\end{itemize}
Each ordinary port now has exactly one opposite-color mate.

\paragraph{Additional data for measuring correlation.}
In each color at both ends of each link add a group $ER$ of two whole-site bundles carrying the shared site. Match $E$ to the other end's $E$ in the same color. Match $R$ locally to a fresh dummy bundle of the opposite color. Here $E,R$ name ports only. No extra data are needed at a free end.

Let $A_i,B_i$ be all data of each color in packet $i$. Allocate distinct template positions for the two orientations, including left and right interfaces. This ensures every link has a single-template reference law on disjoint positions. Per orientation and label at most $4\cdot2^{|V|}$ positions cover occurrences and their mates, and 30 cover all other roles. The multiplicity in Section~\ref{sec:path} suffices.

\paragraph{Compression before the matches.}
On controls project jointly, then on each bundle. On data use typical projections in order of containment, first $A_iB_i$, then each color, then each group, hub and dummy, then each whole port. Unused positions stay as spectators. Each resulting unnormalized vector $v_i$ is $o(1)$-close to its initial purification. Every projected block $Z$ has reduced matrix of rank $\lesssim[H(Z)]$ and norm $\lesssim[-H(Z)]$. Ancestor projections preserve domination by the original density on descent, as each commutes with its own original marginal. After projecting $Z$, further projections act separately on the two sides of its cut.

\subsection{Success probability of the joint tests}\label{sec:joins}

Apply all $P$ and $T$ gates to $\bigotimes_i v_i$. They are disjoint. Write $p$ for the resulting squared norm, $S$ for normalized output entropy divided by $n$, and $g=S-\kappa$ on data, counting physical positions with multiplicity. Put $a_0=100r^2$. We claim
\begin{equation}\label{eq:success}
[-B_*-a_0Me]\lesssim p\lesssim [-B_*+4Me].
\end{equation}
\paragraph{Lower bound.}
An interface $K$ collects the outgoing control and all outgoing cross-packet data ports. In the reference state, for the opposite interface $K'$ one has
\[
 H(K)\le\hc_i+\kappa(K)+D,\qquad H(K|K')\ge\kappa(K)-2D
\]
by \eqref{eq:sibling}. Begin with the identity on the free left interface. An incoming effect of cost $a$ plus the disjoint internal effects $T^2$ has cost at most $a+12rD$. By Section~\ref{sec:match} the outgoing subnormalized density $\sigma_K$ dominates
$[-a-12rD-H(K)-o(1)]Q_K$ for a high-probability projection $Q_K$.

The link effect $P\prod T^2$ has reference cost at most $12rD$. The next incoming effect is its partial trace against $\sigma_K$, positive and monotone in that weight. Sandwich by $Q_K$ and use \eqref{eq:trace}. The new cost is at most
\[
         a+24rD+H(K)-H(K|K')\le a+\hc_i+(24r+3)D.
\]
At the last packet the expectation on the close vector costs at most another $12rD$ beyond the incoming cost. This proves the lower estimate.

\paragraph{Upper bound.}
Drop the $T$ contractions. The controls $C^-,C^+$ in packet $i$ have joint matrix bounded up to subexponential factors by
\begin{equation}\label{eq:control}
[-\hc_{i-1}-\hc_i-\kappa(C^-C^+)+2e]\,\Pi_{C^-}\otimes\Pi_{C^+}.
\end{equation}
This follows from joint compression and \eqref{eq:sibling}. Each internal $P$ has rank at most $[\hc_i+\kappa(CC')+D]$ up to subexponential factors. A free endpoint costs $[\hc_j+\kappa(C)+D]$. All modular terms cancel, with error $2Me+(M+1)D\le4Me$. The same upper bound holds on every shorter path, with its own internal sum, even if some matches are omitted.

\subsection{Estimates for separated windows}\label{sec:windows}

Items are each $A_i,B_i$, all groups, hubs, dummies and ports, and every matched data pair. Controls are excluded. Count identical items once or by role. Put
\[
 L=\sum_{\rm local\ Z}|g(Z)-h(\pi Z)|
     +\sum_{\rm matches\ ab}\max(0,g(ab)-h(\pi a)).
\]
We show $L\le10^6r^4Me+o(1)$. Group items by slot in a list at the first packet they touch and by that packet's index modulo five. At most $20r^2$ classes suffice. For each item take the smallest interval $W$ containing it and its incident matches. Such windows use at most three packets and are separated within a class by at least one omitted packet.

For example, focal packets $2$ and $7$ with neighbors on both sides lead to
\[
 \underbrace{1\quad 2\quad 3}_{W_1}\quad
 \underbrace{4\quad 5}_{\text{omitted}}\quad
 \underbrace{6\quad 7\quad 8}_{W_2}\quad 9 .
\]
The omitted packets separate the windows when one bounds the joint marginal.
\paragraph{A product upper bound.}
Within $W$ retain all internal controls and only incident matches, starting with the $v_i$. Reduce onto the item and multiply by $[B_W]$ for the internal-site sum of $W$. Call the matrix $\sigma_W$. For a class's joint normalized marginal $\tau$,
\begin{equation}\label{eq:product}
p\tau\lesssim[-B_*+4Me]\bigotimes_W\sigma_W .
\end{equation}
Indeed nonincident matches can be dropped since they act on traced systems and commute with all surviving gates. Replace each omitted packet by \eqref{eq:control} after tracing its data. This splits even a single intervening packet into two independent factors. A link between omitted packets costs $[-\hc_j+D]$ including its two nominal scalars by the rank estimate. At a boundary of a window, trace out the omitted control $C$. By typical support and cyclicity the remaining effect is bounded by $[\kappa(C)+2D]I$ from the partial trace of $P$. With its scalar this costs $[-\hc_j+2D]$. An omitted free end costs $[D]$. Adding the losses in \eqref{eq:control} proves \eqref{eq:product}.

\paragraph{Window norms.}
We have $\tr\sigma_W\lesssim[12e]$ by Section~\ref{sec:joins}. Before incident matches a local item's scaled marginal is dominated by $[12e](v_i)_Z$ up to subexponential factors, applying the omission argument within $W$ around its focal packet. Thus with $s_Z=h(\pi Z)+\kappa(Z)$,
\[
 \|\sigma_W\|_\infty\lesssim[-s_Z+13e],\qquad
 (\tr\sqrt{\sigma_W})^2\lesssim[s_Z+13e].
\]
Use rank times trace for the latter, then Lemma~\ref{lem:cut} on the window purification for both bounds after matches.

\subsection{Entropy bounds from the window estimates}\label{sec:signed}

The estimates above control both sides of the entropy error for local items. For matched pairs only an upper estimate is needed. For such a pair $Z=ab$ with scaled pre-match density $R'$, its sole incident match acts on the item itself. Cauchy--Schwarz and \eqref{eq:match} give
\[
 (\tr\sqrt{TR'T})^2=\|T\sqrt{R'}\|_1^2
 \le\tr(T)\tr(TR')\lesssim[s_Z+19e].
\]
\paragraph{Summing the errors.}
Write $\mathcal D$ for base-two relative entropy with possibly unnormalized second argument. From \eqref{eq:success}, \eqref{eq:product}, operator monotonicity of logarithm and subadditivity,
\[
 \sum_W\mathcal D(\tau_W\Vert\sigma_W)
 \le\mathcal D(\tau\Vert\otimes_W\sigma_W)\le n(1000r^2)Me+o(n).
\]
Each summand is at least $-\log\tr\sigma_W\ge-12ne-o(n)$. For a density matrix $\rho$ and positive $\sigma$ supporting it,
\[
 -\log\|\sigma\|_\infty-\mathcal D(\rho\Vert\sigma)
 \le S_{\rm vN}(\rho)
 \le 2\log\tr\sqrt{\sigma}+\mathcal D(\rho\Vert\sigma).
\]
For the upper estimate apply nonnegativity of relative entropy to $\sqrt{\sigma}/\tr\sqrt{\sigma}$ and multiply by two. The lower estimate follows from $\log\sigma\le(\log\|\sigma\|_\infty)I$ on its support. The positive parts of the divergences in one class sum to at most $n(1000r^2+12)Me+o(n)$. Multiplying by the number of classes after dividing by $n$ proves the bound on $L$.

\paragraph{Two global lower bounds.}
Write $A=\bigcup A_i$, $B=\bigcup B_i$, $a_1=a_0+2$. For every choice of replicas $s_i$ let $G=\bigcup_iG_{i,s_i,U_0\cup U_1}$. Then
\begin{equation}\label{eq:global}
\begin{split}
 g(AB)&\ge Mh_*-B_*-a_1Me-o(1),\\
 g(G)&\ge\sum_i(\hc_{i-1}+\hc_i)-B_*-a_1Me-o(1).
\end{split}
\end{equation}
Use the product of initial marginal norm bounds for the cut in question. Controls lie on the complementary side. Matches cost subexponential factors. Normalize by \eqref{eq:success}, use entropy at least minus log maximum eigenvalue, and cancel $\kappa$. The second cut loses at most $I_h(U_0:U_1)+D$ per packet before normalization. There are finitely many choices at fixed $M$.

\subsection{Restoring monotonicity by choosing replicas}\label{sec:monotonicity}

The table $g$ is submodular but may decrease. Its conditional mutual informations equal those of $S$. The same-color $E$ matches give
\[
 g(B)\le\sum_i g(B_i)-\sum_{j=1}^{M-1}I_S(E_j:E'_j)
       \le Mh_*-B_*+4L
\]
by the chain rule and data processing, using the two ends $E_j,E'_j$ in color $B$. Hence $g(A|B)\ge-a_1Me-4L-o(1)$, and symmetrically.

Each ordinary $A$ port $a$ has an opposite mate $b$. Set
$u_a=\max(0,g(ab)-h(\pi a))+|g(b)-h(\pi b)|$. Then $g(a|B)\le u_a$. The same bound holds for extra $R$ and dummy ports. Add these before the extra $E$ ports, using $g(E|R)\le |g(ER)-h(\pi E)|+|g(R)-h(\pi E)|$. Thus extras contribute at most $4L$ given ordinary $A$ and all $B$.

Write $O_{is}$ for ordinary $A$ ports of replica $s$ at $i$. Since $\sum u_a\le 2L$ on ordinary ports, for $K_0=a_1Me+10L+o(1)$,
\begin{equation}\label{eq:deficits}
\sum_{i,s}\Big(\sum_{a\in O_{is}}u_a-g(O_{is}|B)\Big)
   +\TC_S((O_{is})_{i,s}|B)\le K_0 .
\end{equation}
Every term is nonnegative. Choose independent uniform $s_i$ shared by both colors. Put $O_i=O_{i s_i}$, $O=\bigcup O_i$, and
\[
 \delta_i^A=\sum_{a\in O_i}u_a-g(O_i|O\setminus O_i,B)\ge0 .
\]
The expected sum of $I_S(O_i:O\setminus O_i|B)$ is unchanged if $O_i$ in the first slot is replaced by $O_{i,1-s_i}$. This new sum is bounded by the total correlation in \eqref{eq:deficits}, expanding chosen blocks first and unused blocks last. Indeed, expand each $\delta_i^A$ as the within-block deficit from \eqref{eq:deficits} plus $I_S(O_i:O\setminus O_i\mid B)$. The expected sum of the within-block deficits is at most their full sum. The two bounds together give $\E\sum_i\delta_i^A\le K_0$. Fix a common choice with $\sum_i(\delta_i^A+\delta_i^B)\le2K_0$.

Retain the chosen ordinary ports of both colors. Placing $a$ last in its block and bounding every preceding increment by $u$ gives $g(a|O\setminus a,B)\ge u_a-\delta_i^A$. Smaller conditioning sets only increase the increment. Therefore $f(X)=g(X)+\sum_{a\in X}\delta_{i(a)}^{c(a)}$ is a polymatroid on retained ports. The added mass is at most $2rK_0$.

\subsection{Reading the labels and averaging over translates}\label{sec:read}

Let $w_i$ collect all local and incident pair errors from $L$ at packet $i$ (count cross pairs at both ends), plus $r(\delta_i^A+\delta_i^B)$. Thus $\sum_iw_i\le2L+2rK_0$. For retained hubs, groups and singleton ports, $f$ has local discrepancy at most $w_i$. A retained matched pair from $i$ to $j$ has upper discrepancy at most $w_i+w_j$.

\paragraph{Reading one symbol.}
Two ports within a retained hub have conditional entropy in either direction at most $2w_i$ by the hub upper and singleton lower bounds. A local matched pair costs at most $3w_i$, a crossing pair at most $2(w_i+w_j)$. Conditional entropy in a polymatroid satisfies the triangle inequality by adjoining the intermediate variable.

An occurrence therefore reaches its $B$-hub representative at cost at most $5w_i$ in each direction. A shared label connects neighboring representatives through the left $B$-hub, a crossing match, the right $A$-hub, the bridge and the right $B$-hub at cost at most $20(w_i+w_{i+1})$. All four replica combinations were provided.

Use the leftmost available representative for each site label and retain the edge representatives. Replacing a symbol in any set costs at most the larger directional conditional entropy. Comparing against each occurrence group gives a sum over packets of maximum local errors at most $100r\sum w_i$. From \eqref{eq:global}, replacing occurrences and removing duplicates gives joint site entropy at least
\[
 \sum_{j=0}^M\hc_j-a_1Me-100r\sum_i w_i-o(1).
\]
Thus total site correlation is at most $a_1Me+300r\sum_iw_i+o(1)$. Both error sums are bounded by $10^{12}r^8Me+o(1)$. Take a convergent subsequence at fixed $M$ using singleton bounds and subadditivity.

\paragraph{A single table for every finite computation.}
For a requested path of $m$ edges take $M\ge4(m+1)$ and average restrictions to its translates with the specified parity. There are at least $M/4$ choices. Local errors average to at most $4\cdot10^{12}r^8e$. For an interval of $j$ sites group its translates by starting index modulo $j$. Within each class the intervals are disjoint, so their total correlations sum to at most that of all sites. There are $j$ residue classes, and we divide by at least $M/4$ translates. The resulting bound is at most $4\cdot10^{12}r^8je$, within the stated $C_0je$. This completes the proof of Lemma~\ref{lem:path}. \hfill$\square$

\section{From the path lemma to balanced universality}\label{sec:machine}

Lemma~\ref{lem:path} extends to $\QC_N$ by summing extension tables with the given nonnegative weights. Along a convergent sequence use paths $[-j,j]$ with $j\to\infty$. The local estimates bound every fixed singleton and hence every fixed finite subset. Diagonal extraction gives one polymatroid on finite subsets of a doubly infinite path. All following operations involve only finite subsets.

\paragraph{The classical template.}
Fix a finite instruction table and take Chen's information variables and costs \cite[Sections 2.1--2.2 and Lemma 2]{ChenImages}. $U_z$ contains all site variables of parity $z$. Put both directions of the bridge variables and all edge masks in $E$. The defect $\Delta$ is the sum of the specified nonnegative Shannon costs, including $I(U_0:U_1)$ and total correlation of the three frames at each site. Every test fits into one adjacent packet. We use Chen's actual list of tests, including the stationary first-edge test. The finite binary models in Section 2.4 of that work supply the reverse direction.

Configurations involve a control and one or two stacks with bottom markers. Each depth occupies a site at that distance from the head on the corresponding side. Each slot contributes the conditional entropy of its head frame given the control, digit and edge evidence for its column. The potential $\phi$ sums over three columns. An instruction with $k$ sources and $l$ targets, $k+l\le3$, uses three cyclic placements into distinct columns. This lets two equal sources enforce approximate doubling.

\paragraph{Replacing exact template copies.}
Put $\Lambda=D+\Delta(h)$, so $0\le e\le\Lambda$. Let $F$ sum the six frame entropies on $h$. Take an integer $W\ge1$ bounding the expanded coefficient $\ell^1$ norms of individual tests, within-site frame correlations, one-site frame sums and empty-word potentials. Put
\[
          L_0=(1+WC_0)\Lambda,\qquad b_0=4096 L_0 .
\]
On the path, each test costs at most $L_0$. Empty-word potentials differ from their designated forms on $h$ by at most $L_0$. Every potential is between zero and $F+L_0$ by monotonicity and subadditivity. On any interval of $m$ sites the frame total correlation is at most $2mL_0$, combining within-site costs with Lemma~\ref{lem:path} and data processing.

\subsection{Local errors in the decoder}\label{sec:decoder}

We track the errors in Chen's decoder \cite[Section 2.3]{ChenImages} when local copies agree only approximately. Fix one placement. Write $f$ for our path polymatroid, $m$ for the length of the occupied union, $X_I$ for all source columns there, $X_h$ for their head frames, $E_o,E_n$ for old and new evidence, and $G$ for the masks.

Each old evidence has at most $3m$ pieces, each obtainable given its own frame column at cost $L_0$. Hence $f(E_o|X_I)\le3kmL_0$. For the individual source contributions $\phi_a$ one has
\[
       \sum_a\phi_a-f(X_h|E_o)\le(2+3k)mL_0 .
\]
Indeed the difference is the total correlation of head frames paired with their evidence, minus that of the evidence alone. Enlarge each pair to its full column with evidence and use the frame bound.

Masks are grouped on disjoint blocks, the central block and the remaining occupied positive depths. Each block costs at most $L_0$ for leakage to its own sources and $L_0$ for recovery from its full frames. Thus
\[
 I_f(G:X_I)\le mL_0+2mL_0+mL_0,\qquad
 I_f(G:X_h|E_o)\le(4+3k)mL_0 .
\]
For the first bound, add the block leakages and total correlation of the enlarged blocks. For the second, adjoining the old evidence costs at most its conditional entropy given $X_I$.

Chen's recovery order first reads auxiliary values at positive old depths, then the omitted masks for a nonempty pop, then the new items by the root, first-edge and tail clauses. These cost at most $kmL_0$, $lL_0$ and $3lmL_0$. Thus $f(E_n|E_oG)\le(k+4l)mL_0$. Decoding $X_h$ given $E_o,G$ and destination heads costs at most $L_0$. By the chain rule the sum of destination contributions is at least the source sum less $(7+7k+4l)mL_0$.

Summing placements yields, simultaneously for every instruction,
\begin{equation}\label{eq:instruction}
\sum_a\phi(\mathrm{source}_a)
        \le \sum_j\phi(\mathrm{target}_j)+m b_0 .
\end{equation}
Comparing a one-sided entry with the two-sided entry having empty left stack costs at most $3L_0$ by the entry tests. For a terminal instruction, the direct guard test costs at most $3L_0$. The same path table works for every branch.

\subsection{The computation tree and its convergent series}\label{sec:tree}

For a computably enumerable language $\mathcal W$ of nonempty words with letters in $\{0,1\}^p$, put $s=2^p$, $q=2s$, $\xi(w)=\sum_i2^{-i}w_i$. Use the machine in \cite[Section 3 and Lemma 3]{ChenImages}, starting at head $-|w|$ with the reversed word on the right. Let $J_w$ be its one-sided entry potential. It runs forever off $\mathcal W$. Two equal sources give
\[
 J_w\le (|w|+4)b_0\qquad(w\notin\mathcal W).
\]
Indeed the $j$th step uses at most $|w|+j+2$ sites. Discount \eqref{eq:instruction} by $2^{-j-1}$, include the entry cost and let the bounded final term tend to zero.

Introduce one-sided potentials $V_w=(M_w,X_w)$ as in Chen's arithmetic construction, with target identities
\[
 q M_w=J_w+\sum_b M_{wb},\qquad
 2q X_{w,i}=\sum_b(X_{wb,i}+b_i M_{wb}).
\]
A push and its reverse pop compare a shifted child value in both directions. Two stationary instructions implement an addition in both directions. Expand into binary additions with separate intermediate controls. Each identity therefore has error at most $A_0(|w|+2)b_0$, taking $A_0$ larger than the number of operations and leaf occurrences in the expanded expression trees.

For $u=(1,0)$ and $T_b(m,x)=(m,(x+bm)/2)$ the recurrence is $V_w\simeq q^{-1}(uJ_w+\sum_bT_bV_{wb})$. These maps are nonexpansive in sup norm, and the word product sends $u$ to $(1,\xi(w))$. At depth $j$ the remainder is bounded by $2^{-j}(F+L_0)$. The sums of $(j+2)2^{-j}$ and $(j+4)2^{-j}$ over $j\ge0$ are 6 and 10. The empty-word forms $V_\varnothing^{\,h}$ on the original table satisfy
\begin{equation}\label{eq:series}
\left\| V_\varnothing^{\,h}-
 \sum_{w\in\mathcal W}q^{-|w|-1}J_w(1,\xi(w))\right\|_\infty
 \le K_1\Lambda,
\end{equation}
where $K_1=(1+WC_0)(1+4096(6A_0+10))$. The series is absolutely convergent. This argument already applies on the closed source cone.

\paragraph{An arithmetic example.}
For the three accepted words $(10,01,11)$, $(01)$ and $(01,00)$ over two-bit letters, take each word's entry multiplicity as in Section~\ref{sec:selector}. The three contributions at the root, before the common factor of three, are $(8,5,3)$, $(2,0,1)$ and $(4,0,2)$. The resulting $(14,5,6)$ can be checked by the two displayed recurrences at six prefixes.

\subsection{Selecting a single enumeration}\label{sec:selector}

\paragraph{Exact witnesses.}
For an accepted $v$, Chen's finite model uses $j=q^{|v|+1}2^{|v|}$ entry roots at $v$. For $v=wu$ give the mass and coordinate controls counts $q^{-|u|-1}j(1,\xi(u))$, zero elsewhere. These are integers. Shifted counts and partial sums give bijections for arithmetic, while the finite accepting run uses $2^t j$ roots at step $t$ with each source assigned two children. The injections of \cite[Lemma 2]{ChenImages} thus give binary linear data with $\Delta=0$ and root $3\cdot2^{|v|}(1,\xi(v))$. Repeating each label identically makes $D=0$.

\paragraph{A fixed language for dimension $d$.}
Dovetail all enumerators of rational $d$-vectors. At index $i\ge0$ turn each nonzero vector into a positive multiple $y\in(-1,1)^d$ with dyadic coordinates by clearing denominators and scaling. Put $t_i=2^{-i-1}$. Encode $(t_i,t_i^2,(y+\mathbf{1})/2)$ by a nonempty common-length binary expansion, so $p=d+2$. Undo the affine change using the mass. The resulting forms $(M,U,V',X)$ satisfy \eqref{eq:series} with generators $(1,t_i,t_i^2,y)$ and constant $K_2=3K_1$.

Fix a nonzero target $\mathcal K=\cone D_*$ of index $i$. Take a rational projection $\Pi$ onto its span $W_*$ and $a\in W_*$ rational with $a+([-r_0,r_0]^d\cap W_*)\subseteq\mathcal K$, $r_0>0$ rational. Sum a basis from the list and use the norm of its coordinate inverse. Put $P_0=\|\Pi\|_{\infty\to\infty}$. Use
\begin{equation}\label{eq:selector}
\Pi X+(\alpha(V'-2t_iU+t_i^2M)+\gamma\Lambda)a,
\quad
 \begin{cases}
 \alpha r_0t_i^2/4>P_0,\\
 \gamma r_0>K_2(P_0+4\alpha\|a\|_\infty).
 \end{cases}
\end{equation}
Take positive rational $\alpha,\gamma$ satisfying the strict bounds. On its own normalized generators the map returns $y$. Every other index $j$ satisfies $|t_j-t_i|\ge t_i/2$. A convergent conic series belongs to the finite cone of its terms by \cite[Lemma B]{ChenImages}. Indeed, choose a basis of the span from terms with positive coefficients. After keeping a long enough prefix containing this basis, express the remaining tail in that basis. Its coordinates tend to zero and can be absorbed in those positive coefficients. Clearing denominators scales the entire image by a common positive factor. The zero cone uses the zero map.

\paragraph{Why the error correction is exact.}
Each normalized generator of a wrong index contributes a vector $\Pi y+\alpha(t_j-t_i)^2a$. Divide by the positive multiplier of $a$ to see a point of the stated relative ball. The error vector in $W_*$ has norm at most $K_2(P_0+4\alpha\|a\|_\infty)\Lambda$. If $\Lambda=0$ it vanishes. Otherwise divide it by $\gamma\Lambda$ and use the same ball. All corrected outputs therefore belong to the finite conic hull, even if it is nonclosed. Since every enumerated ray has an exact binary linear witness, this proves Theorem~\ref{th:balanced}. \hfill$\square$

\section{Reduction to pairs on a bipartite graph}\label{sec:pair}

We first prove the conic statement of Theorem~\ref{th:graph}. Every substitution below has two properties. Its error on an arbitrary quantum state is controlled by a nonnegative linear form in the observed data, and the error form vanishes on the prescribed classical lifts.

\paragraph{A rule for absorbing errors.}
Suppose the old matrix $L$ takes its values in $\mathcal K=\cone D_*$. From new observations suppose linear forms $W$ reproduce the old data $v$ of a restriction to designated representatives within $cD'$ in sup norm. Here $D'\ge0$ is a linear charge vanishing on all intended classical lifts. Use the relative ball and projection of Section~\ref{sec:selector}. The new map
\[
                  \Pi LW + tD'a,\qquad t r_0>c\|\Pi L\|_{\infty\to\infty},
\]
equals $Lv$ plus an element of $\mathcal K$. This works also at zero charge. Clear denominators and iterate. The exact classical rays survive. For the zero target use zero throughout.

\paragraph{Tuple registers.}
For each subset of the old $n_0$ parties build a binary tree of fresh tuple registers. A gate has inputs $X,Y$ and output $Z$. Call all tree and original registers working registers. Give each $w$ three private reserves $w_i$. Let $D_1$ sum $S(w|w_i)+S(w|w_j)$ over $w$ and $i<j$. Weak monotonicity makes each summand nonnegative. Combining the three pair sums gives $|S(w|w_i)|\le D_1$, so $S(w|R)\ge-D_1$ for any other working set $R$. Hence $H'(J)=S(J)+|J|D_1$ is a polymatroid there.

Charge $u=H'(X|Z)$, $v=H'(Y|Z)$ and
\[
 t'=H'(Z)-H'(XY)+u+v=H'(Z|XY)+I_{H'}(X:Y|Z).
\]
All use only singleton and pair observations. Replacing $XY$ by $Z$ with arbitrary disjoint spectators changes $H'$ by between $-u-v$ and $t'$. For $S$ allow another $D_1$. Thus $c=n_0$ works for charge $D_1+\sum(u+v+t')$. On diagonal states take the actual tuple at every gate and identical copies in the reserves. Then $D_1=u=v=t'=0$ at each gate. The measured entropy of a tree root is precisely the required original subset entropy.

\subsection{Bounding the number of measured neighbors}\label{sec:degree}

\paragraph{Copying incidences.}
Represent each old register by an even cycle of at least four hubs with one private leaf at each hub. Pick one hub as the register representative. Make cycles large enough that each requested pair can use a dedicated leaf at either required parity. Connect such leaves of different components by one external edge, respecting the bipartition. Use one leaf per incidence. The maximum degree is three so far.

For each hub $x$ sum the three weak monotonicities $S(x|u)+S(x|v)$ for pairs of distinct internal neighbors of $x$. Let $D_2$ total these charges. Then $|S(x|u)|\le D_2$. To bound the reverse direction for a leaf $z$, let $y,y'$ be the two neighboring hubs of $x$. Then
\[
 S(z|y)\le S(z|x)+I(z:x|y)
          \le S(z|x)+2D_2,
\]
since $S(x|yz)\ge-S(x|y')\ge-D_2$. Thus $S(z|x)\ge-D_2$ by weak monotonicity. Charge
\[
           D_3=D_2+\sum_{\rm leaves\ }(S(z|x(z))+D_2).
\]
Both directions on every internal edge have absolute conditional entropy at most $D_3$.

Let $R$ be a spectator in another component. To replace the leaf $z$ by its hub $x$, use strong subadditivity for the upper bounds and weak monotonicity against $y$ for the lower bounds. Since $S(z|y)\le3D_3$, we obtain
\[
 -3D_3\le S(z|xR)\le D_3,\qquad -D_3\le S(x|zR)\le D_3.
\]
Subtracting gives $|S(zR)-S(xR)|\le4D_3$. Adjacent hubs cost at most $2D_3$ by using spare neighbors. The two walks to representatives use at most the number of vertices so far. Singletons are still read at representatives. Identical copies have zero charge.

\paragraph{Removing the singleton observations.}
At each old vertex $x$ add a fresh neighbor $r$ and attach two fresh leaves $a,b$ to $r$. Then $E_x=S(ra)+S(rb)\ge S(r)+S(rab)\ge S(r)$. Use $S(xr)$ for $S(x)$ with error at most $E_x$ by Araki--Lieb. Charge $\sum_x E_x$ and use constant added systems on the classical lifts. The degree is at most four. All incidences can be specified for the full list of old observations in advance. Applying the error correction of Section~\ref{sec:pair} at each step gives the conic assertion. Each generator is preserved on its classical lift up to a common positive rescaling from clearing denominators. All bounds on errors depend only on the old system count and the fixed graph construction.

\section{Realizing the full image on individual finite states}\label{sec:flag}

To realize each finite conic combination on a single state we must eliminate the extra entropy of a shared classical flag. Let $V$ now be the $v$ input positions of the balanced map $L$ in Theorem~\ref{th:balanced}. Add a label $F$ and use $100(b+1)^2$ physical positions per label for $b=v(2^v+2)$. Write $d_0$ for their total count. Define $\kappa,h,D$ as in Section~\ref{sec:path} on this enlarged input. Put
\[
 f=h(F),\qquad h'(J)=h(JF)-f .
\]
The forms $D,h'$ vanish on common-bit and modular tables.

\begin{lemma}[Conditioning on a flag]\label{lem:flag}
For every finite-dimensional input there is $Q\in\QC_v$ and a possibly signed modular table $m$ with
\begin{equation}\label{eq:flag}
\|Q-m-h'\|_\infty\le 10^7d_0^5D.
\end{equation}

\end{lemma}

\paragraph{A second chain of packets.}
Use $M$ independent purifications of the $n$-copy input. Each packet has two $F$ controls, individually compressed, joined to neighboring controls by $P$. Take a separate group $G_J$ for every nonempty $J\subseteq V$, plus two more full groups. A group has one occurrence for each $x\in J$. Each occurrence contains two $F$ ports to match along the chain and a separate whole port of labels $\{x,F\}$ for each other occurrence of $x$ in the packet. Match every such pair once. Match along the chain at the same occurrence. All data matches use $T$, with disjoint endpoints and distinct physical names at opposite interfaces. The number of occurrences is at most $b$, and $2+2b+2b^2$ positions suffice apart from reference and distinguished names.

Compress data by typical projections of all data together, then groups, then occurrences, then whole ports. Denote squared norms after controls alone and after everything by $p_0,p$. Then
\[
 [-(M-1)f-100d_0^2MD]\lesssim p\le p_0\lesssim[-(M-1)f+3MD].
\]
For the lower bound Section~\ref{sec:joins} applies since each complete interface carries only $F$, with $D$ as the sole error. In particular $H(K)\le f+\kappa(K)+D$ and $H(K|K^\prime)\ge\kappa(K)-2D$ on a link. For the upper bound remove the last packet repeatedly. Its incoming control marginal is bounded by $[-f-\kappa(C)+D]I$ up to subexponential factors. Tracing its link over $C$ costs $[\kappa(C)+2D]$, leaving the shorter chain. No independence of the two controls is assumed.

\subsection{A trace estimate for trees of matches}\label{sec:flagtree}

For a node $Z$ (group or occurrence), let $W_Z$ be its projection followed by its descendant projections. For a whole port $U$ in $Z$,
\[
 \tr W_ZW_Z^*\lesssim[H(Z)],\quad
 \tr_{Z\setminus U} W_ZW_Z^*\lesssim[H(Z)-H(U)]I.
\]
For the second estimate replace $\Pi_Z$ by $[H(Z)]\omega_Z$ up to subexponential factors, drop traced sibling contractions, descend using that each descendant cutoff commutes with its own original marginal, and end with the cutoff on $U$.

Select same-level nodes joined by a tree of data matches. On the union of these nodes the normalized marginal $\sigma$ satisfies
\begin{equation}\label{eq:tree}
(\tr\sqrt\sigma)^2\lesssim(p_0/p)
 \left[\sum_Z H(Z)-\sum_{\rm tree\ edges\ }(h(J_{\rm edge})-3D)\right].
\end{equation}
Here $J_{\rm edge}$ is the common port label set. Apply controls first. Immediately before the selected node projections the squared norm is at most $p_0$. Act on this side of the cut by $T_{\rm tree}(\bigotimes W_Z)$, then use Lemma~\ref{lem:cut} for all other matches. Schatten Cauchy--Schwarz bounds the squared nuclear norm by $p_0/p$ times the squared Hilbert--Schmidt norm of this operator. In its trace, remove one leaf at a time using the preceding partial trace and \eqref{eq:match}. Each leaf costs at most $[H(Z)-h(J_{\rm edge})+3D]$. The final node costs $[H(Z)]$. More explicitly each removed leaf with incident port $U$ contributes a factor bounded by
\[
 [H(Z)-H(U)+\kappa(U)+2D]\le [H(Z)-h(J_{\rm edge})+3D].
\]
The remaining edge gates avoid the port at which this effect arrives. Thus the remaining trace is a positive linear functional of the effect even if it does not commute with the parent density.

Bundle each occurrence across all packets. Put $q(J)=Mh(JF)-(M-1)f$ for nonempty $J$, $\eta=1000d_0^2MD+o(1)$ and $g=S-\kappa$ as before. Then
\[
 \begin{gathered}
 g({\rm all})\ge q(V)-\eta,\quad |g(G_J)-q(J)|\le\eta,\\
 |g(a)-q(x)|\le\eta,\qquad g(aa')\le q(x)+\eta\quad (a,a'\text{ of label }x).
 \end{gathered}
\]
Lower bounds follow from the compressed node norms divided by $p$, using Lemma~\ref{lem:cut}. For upper bounds apply \eqref{eq:tree} and $S_{\rm vN}(\sigma)\le 2\log\tr\sqrt\sigma$. On a group or occurrence use a chain of $M-1$ flag links. For two occurrences use this chain on one and attach the second in each packet by a full $\{x,F\}$ match. The extra $M h(xF)$ cancels.

\subsection{From conditional tables to finite conic combinations}\label{sec:finite}

For each occurrence $a$, take a bundled full group avoiding it and add all other occurrences except $a$. Every added increment of $g$ is at most $2\eta$ by the pair estimate and submodularity. The lower bound on the full table therefore yields
\[
 g(a|{\rm all}\setminus a)\ge -(2b+2)\eta .
\]
This lower bound persists under smaller conditioning. Retain one occurrence of each label. Compare a subset of these occurrences to the corresponding group $G_J$ by growing both to their union. Every added duplicate costs between $-(2b+2)\eta$ and $2\eta$, so the retained adjusted table $g$ differs from $q$ by at most $10d_0^2\eta$ in sup norm.

Divide by $M$ after the initial $1/n$ scaling. Raw singleton entropies are bounded by the estimates and the modular sums per packet, fixed for the input. Use subadditivity and extract subsequences first as $n\to\infty$ for fixed $M$, then $M\to\infty$. The retained raw table limits to $Q\in\QC_v$. The subtracted terms give a modular $m$ and $q(J)/M=h'(J)+f/M$. This proves \eqref{eq:flag} and Lemma~\ref{lem:flag}. \hfill$\square$

\paragraph{Using balance.}
In the notation of Section~\ref{sec:selector} take
\[
        L'H=\Pi Lh'+tDa,\qquad
        t r_0>10^7d_0^5\|\Pi L\|_{\infty\to\infty}.
\]
Balance gives $Lm=0$, so \eqref{eq:flag} and the relative ball put $L'H$ in $\mathcal K$. This comparison extends to closed cone inputs by summing the comparison tables and taking limits. Indeed $|\kappa_a|\le H(a)$ bounds the modular sums for convergent conic inputs, and \eqref{eq:flag} then bounds the raw tables. Clear denominators. Original binary witnesses lift with $F$ constant and deterministic repetitions.

\paragraph{A single finite law.}
For a desired combination of lifted witness tables $\sum_j c_j H_j$, take an integer $l\ge\max(1,\sum c_j)$. Use $l$ independent copies of witness $j$ with probability $c_j/l$ and a deterministic remainder branch. Give every party the branch flag. Each nonempty entropy equals the desired combination plus the flag entropy, annihilated by $L'$. Thus the entire image occurs on finite diagonal states. The reduction of Section~\ref{sec:pair} preserves these lifts by deterministic tuples, copies and constant auxiliary systems. This proves Theorem~\ref{th:graph}. \hfill$\square$

\section{Undecidability for products of tensor norms}\label{sec:norm}

Take the graph and the three rows $A,B,C$ from Theorem~\ref{th:threshold}(2). For $x=4n+1$ put
\[
 c(x)=(2x^2-1)A-4xB+2C .
\]
These are signed integer exponents indexed by measured edges. The linear inequality $c(x)\cdot p\ge0$ holds on every finite-dimensional mixed state exactly when $n\notin K$. The same dichotomy holds for the balanced version in Theorem~\ref{th:balanced}.

\begin{theorem}[Tensor-norm inequalities of fixed order]\label{th:tensor}
Add one unmeasured purifying leg. For an arbitrary nonzero complex tensor $T$ write $M_e$ for the flattening with the two legs of edge $e$ on its row side. Let $\|\cdot\|_*$ be the sum of singular values and $\|\cdot\|_{\rm op}$ the largest. Given $n\in\nat$ and $x=4n+1$, the problem of deciding universal validity of
\begin{equation}\label{eq:norm}
\prod_{c_e(x)>0}\|M_e\|_*^{c_e(x)}
 \prod_{c_e(x)<0}\|M_e\|_{\rm op}^{-c_e(x)}
 \ \ge\ \|T\|_F^{\sum_e|c_e(x)|}
\end{equation}
is co-c.e.-complete (its complement is complete among computably enumerable sets), with leg dimensions unrestricted. All legs may even be required to have one common power-of-two size.

\end{theorem}
\begin{proof}
For $t=\|T\|_F^2$ the eigenvalues of $M_eM_e^*/t$ form the probability vector of the reduced state. Monotonicity of R\'enyi entropy in its order gives
\[
 \log_2(t/\|M_e\|_{\rm op}^2)\le S(e)
          \le\log_2(\|M_e\|_*^2/t).
\]
Apply the upper endpoint to positive coefficients and the lower to negative ones. Exponentiation gives \eqref{eq:norm}.

On a violating binary linear law use the unnormalized tensor
$T=\sum_z |L_1z,\ldots,L_Nz,z\rangle$ with entries zero and one. Every observed marginal is uniform on its support, so both bounds are equalities. Zero padding preserves all singular values apart from extra zeros. Thus \eqref{eq:norm} fails exactly on the halting inputs. Failure is computably enumerable by density of rational complex arrays and strictness, or by enumerating the binary witnesses. The graph and the tensor order are fixed. The input $n$ determines the signed exponents, and hence which norm is used for each flattening.
\end{proof}

\section{Optimization with a one-bit entropy budget}\label{sec:bit}

\begin{theorem}[One-bit optimization]\label{th:bit}
There is one finite bipartite graph of maximum degree four and one edge $e$ such that, for integer linear scores $G$ on its edge entropies, the finite values of
\[
                   \sup_{\rho:\,p_e\le1}G(p)
\]
are precisely the nonnegative left-c.e. reals. The constructed suprema are unchanged for diagonal states.
\end{theorem}

A left-c.e.\ real is the limit of a computable nondecreasing sequence of rational lower bounds. We prove the realization first, followed by the converse.

\paragraph{From an enumeration to a score.}
First let $0\le\alpha\le1$ be left-c.e. In \eqref{eq:series} use a fixed language of dyadic triples $(t_i,t_i^2,y)$, where $t_i=2^{-i-1}$ and $0\le y<1$ lies strictly below a rational printed by program $i$. Use all programs together and choose one whose lower bounds have supremum $\alpha$. Write $(M,U,V',X)$ for the four root forms. Put $b=4/t_i^2$ and
\[
 J_i=X-b(V'-2t_iU+t_i^2M)-K_1(2+4b)\Lambda .
\]
All coefficients are integers. Comparing $J_i$ to $\alpha M$ on the series, a wrong index loses at least one by the squared tag gap. On index $i$, $y<\alpha$. The penalty covers the error in \eqref{eq:series}, since $1+\alpha+b(1+t_i)^2\le2+4b$. Thus $J_i\le\alpha M$. At an exact accepted witness of the chosen index, $J_i=yM$ with $M>0$.

\paragraph{Replacing the mass by one party.}
At the root, $M=\sum_{c=1}^3 h(B_c|E_c)$ for frames $B_c$ and their empty-stack evidence tuples $E_c$ from \cite{ChenImages}. Write $B,E$ for the concatenations. Enlarge the template with a replicated new label $Y$. Define its adjusted table $h'$ and defect $D'$ using Section~\ref{sec:path} on the enlarged set. Keep the old score on the original subsystems. Strong subadditivity only decreases the old private increments, so
\[
 M\le\sum_c h'(B_c|E_c)
 \le h'(B|E)+\TC_{h'}(B_cE_c:c).
\]
The difference between the sum and $h'(B|E)$ is exactly the displayed total correlation less $\TC_{h'}(E_c:c)$.

\subsection{Implementing the budget on one measured edge}\label{sec:budget}

Weak monotonicity against two distinct siblings of $Y$ gives $-\kappa'_Y\le D'$ at its distinguished register. Since $h'(B|E)\le h'(Y)+h'(B|EY)$, put
\[
 P=D'+h'(B|EY)+\TC_{h'}(B_cE_c:c),\qquad G_0=J_i-P .
\]
Then $M\le S(Y)+P$ and $G_0\le\alpha S(Y)$. In the binary models the three frame columns with evidence are independent and the evidence is a linear function of the frame. Use for $Y$ complementary coordinates to the evidence in $B$, copied to all its siblings. Then $P=0$, $S(Y)=M$ and $G_0=yM$.

Apply Section~\ref{sec:pair} to this scalar problem, keeping the representative for $Y$. For each approximate readout subtract $c\|G_{\rm old}\|_1D'$ from the substituted score, using the charge and error factor of that step. The new score is no larger than the old one on the representatives. For the final step replace the budget by $p_e=S(Yr)$ and subtract an additional $E_Y$ to cover $S(Y)-p_e$. All charges vanish on the lifts. Thus $G\le\alpha p_e$ with $G=yp_e$ on the lifted witnesses.

\paragraph{Actual finite laws.}
Use $\ell$ independent copies of such a witness with probability $u$, and a deterministic branch otherwise. Supply the same branch flag to every party. Every nonempty marginal has entropy $h_2(u)+u\ell H_{\rm old}$, with $h_2$ binary entropy. For large $\ell$ choose $u\in[0,1/(\ell M)]$ giving $h_2(u)+u\ell M=1$ by continuity. Then $u\to0$ and the score tends to $y$. For $\alpha>0$, taking $y\uparrow\alpha$ gives the supremum. The value zero is realized on a product pure state. For general finite $\alpha$ first divide by an integer upper bound and multiply the score back.

\paragraph{The converse.}
Let $g_D$ be the maximum under the budget and local dimension cap $D$. Compactness gives attainment. We show that $g_D$ is computable uniformly in $D$. Pad to $D$ and parametrize mixed states by normalized purifications with a sufficiently large fixed ancillary dimension. Finite rational nets on the unit sphere and effective continuity of entropy give upper semidecision for $g_D<t$ by covering the sphere with $\{p_e>1\}\cup\{G<t\}$. Entropy is computable by eigenvalue approximation and the continuous extension of $-x\log_2 x$ at zero.

For lower semidecision, strict-budget states are dense in the feasible set. At equality, filter the two edge systems together by $I+\epsilon|v\rangle\langle v|$ for a top eigenvector of their joint state, then normalize. Its largest eigenvalue increases while the rest shrink proportionally. Entropy strictly decreases. The filter tends to identity. Rational approximation now preserves strict slack. The same argument works for diagonal laws with a coordinate filter. Hence $g_D$ is computable uniformly in $D$ and nondecreasing as $D$ grows. Its finite limit is left-c.e., proving Theorem~\ref{th:bit}. \hfill$\square$

\subsection{The dimension cost of approaching a halting probability}\label{sec:dimension}

Fix a universal prefix-free machine $U$ with positive integer outputs. Put
\[
 m(j)=\sum_{U(w)=j}2^{-|w|},\quad
 \Omega_U=\sum_jm(j),\quad T(D)=\sum_{j>D}m(j).
\]
Choose the score from Theorem~\ref{th:bit} with supremum $\Omega_U$ and let $g_D$ denote the corresponding optimum when every local dimension is at most $D$.

\begin{corollary}[Dimension growth]\label{cor:growth}
For this fixed score there are constants $c,C>0$ such that
\begin{equation}\label{eq:tail}
cT(D)\le\Omega_U-g_D\le CT(D).
\end{equation}
The least local dimension required for a score greater than $\Omega_U-2^{-k}$ eventually exceeds every total computable function of $k$. Both statements also hold when the competitors are restricted to diagonal states.
\end{corollary}
\begin{proof}
We use two standard facts \cite{Andreev,Bienvenu}. The halting probability is noncomputable, since upper approximations combined with dovetailing would settle all halts up to any given length. Also $m$ dominates each lower semicomputable semimeasure up to a positive factor. For the latter, split enumerated dyadic mass increments into powers of two, allocate prefix codes by Kraft--Chaitin and simulate with fixed overhead.

Apply domination to $g_D-g_{D-1}$ with $g_0=0$ to obtain the upper bound. Since $g_D<\Omega_U$, search effectively for a strictly increasing $f$ with $\sum_{j\le f(D)}m(j)>g_D$. The pushforward of $m$ under $f$ is again a lower semicomputable semimeasure. Thus $\Omega_U-g_D\ge T(f(D))\ge cT(D)$.

By \eqref{eq:tail}, the least dimension for score $>\Omega_U-2^{-k}$ lies between the tail thresholds $\min\{D:T(D)<2^{-k\pm O(1)}\}$ of Andreev \cite{Andreev}. It eventually exceeds every total computable function $a(k)$. Indeed a self-delimiting code for $k$ can print $a(k)+1$ in $O(\log k)$ bits, so $cT(a(k))>2^{-k}$ eventually. The proof for diagonal competitors uses the corresponding computable sequence of diagonal optima and the same supremum.
\end{proof}

\section{The first-order theory of the entropy curve}\label{sec:logic}

For $x\ge0$, $\dist(x,2\nat\cup(4K+1))\le1$. The curve is therefore $4$-Lipschitz on the nonnegative half-line. Yet approximation to error strictly less than one at the test integers would decide halting. There is a stronger logical conclusion.

\begin{theorem}[Logical complexity of the curve]\label{th:logic}
The first-order theory of $(\R,+,\beta)$ and true second-order arithmetic with full semantics are computably many-one reducible to one another. In fact the interpretation of arithmetic works for every choice of $K$, even the empty set.
\end{theorem}
\begin{proof}

We recover the real field and its natural numbers from addition and the curve. Zero is the additive identity, $1$ is the additive inverse of $\beta(0)$, and the range of $\beta$ is $[-1,\infty)$. Thus nonnegativity of $x$ is definable by membership of $x-1$ in this range. For $x\ge0$,
$\beta(-x)=2x^2-1$. This defines squaring everywhere using absolute values. Polarization defines multiplication. Finally
\[
   t\in\nat\quad\Longleftrightarrow\quad
            \beta(2t)=\beta(2t+2)=-1 .
\]
Two odd inserted labels can never differ by two. The paired test removes all such labels, and negative arguments cannot pass.

We next encode subsets by real numbers.
A subset $P\subseteq\nat$ is represented by $\sum_{j\in P}2\cdot3^{-j-1}$. Its membership relation reads ternary digits, using the expansion with digits $0,2$ only. To avoid endpoint conventions, require for each $k$ a length-$k$ word on $0,2$ whose ternary value $v$ satisfies $v\le x\le v+3^{-k}$. These intervals at fixed depth are disjoint. The arithmetic of finite words and integer powers is definable on $\nat$ by coding finite computations. The intervals therefore give a first-order definition including both endpoints. Quantification over their real codes gives full set quantification.

Conversely, sets of integers code fast rational Cauchy names, with field operations arithmetical on names. The label predicate is computably enumerable and the graph of the minimum over integer labels is arithmetically expressible by an attaining label and comparisons against all others. This translates first-order sentences back. In particular the curve has no definition in any o-minimal expansion of the real field.
\end{proof}

\end{document}